\documentclass[11pt]{article}
\usepackage[a4paper,margin=29mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hidelinks,pdfencoding=auto]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={A linear lower bound for the degrees of diagonals modulo primes},
pdfauthor={Obinna Okechukwu},pdfsubject={Diagonals of algebraic power series},
pdfkeywords={diagonals, algebraic power series, reduction modulo primes, ramification}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\diag}{\operatorname{Diag}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\dd}{\partial}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\OK}{\mathcal O}

\title{A linear lower bound for the\\degrees of diagonals modulo primes}
\author{Obinna Okechukwu}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Let $f$ be the diagonal of an algebraic power series over the rationals.
Its reductions modulo sufficiently large primes are algebraic by the
theorem of Furstenberg and Deligne. Adamczewski and Bell proved a
polynomial upper bound for their degrees. We prove that if $f$ is
transcendental, these degrees are at least $c_f p$ for some $c_f>0$
and every sufficiently large prime $p$. This answers a question of
van der Poorten (1993) for rational diagonals. When the geometric Galois
group has order prime to $p$, some branch has ramification index at
least $c_f p$. The local argument uses divided derivatives to read
$h$ digits of an exponent at a cost in pole order proportional to
$p^{h-1}$. It gives a short proof that bounded degrees on any infinite
set of primes force algebraicity. For the linear bound we pass from
conjugate functions to their lines and lift the logarithmic derivatives
of a bounded number of summands.
\end{abstract}


\section{Introduction}

A polynomial relation for a power series has two degrees. Reduction
modulo $p$ may leave one small while the other grows without bound.
For example, $\sum_{j\ge0} j!\,x^j$ becomes a polynomial of degree
$p-1$ modulo $p$. Its equation has degree one in the unknown, but
there is no fixed finite list of monomials on which to look for a
relation in characteristic zero.

Van der Poorten asked whether this obstruction disappears for diagonals
of rational functions \cite{vdP}. We use the formulation recorded by
Adamczewski, Bostan and Caruso \cite[\S5.1]{ABC}.
Let $F\in\Q[[z_1,\ldots,z_s]]$ be algebraic over $\Q(z_1,\ldots,z_s)$,
and put
\[
 f(x)=\diag F=\sum_{j\ge0}[z_1^j\cdots z_s^j]F\,x^j .
\]
For every sufficiently large prime the series $f$ can be reduced
coefficientwise and its reduction $f_p$ is algebraic.
Write $k=\overline{\F}_p$ and
\[
 d_p=[k(x,f_p):k(x)],\qquad G_p=\Gal(E_p/k(x)),
\]
where $E_p$ is the splitting field of the minimal polynomial of $f_p$.
Extending constants does not change the degree here. Indeed a relation
over $k$, after clearing denominators, gives one over $\F_p$ by expanding
its finitely many constants in a basis over $\F_p$.

\begin{theorem}\label{th:bounded}
The diagonal $f$ is algebraic over $\Q(x)$ if and only if $d_p$ is
bounded on some infinite set of primes.
\end{theorem}

The question in \cite{ABC} asks whether a transcendental diagonal can
have bounded degrees at all sufficiently large primes. Theorem~\ref{th:bounded}
gives $d_p\to\infty$. We first prove this assertion by bounding the
missing degree. A second argument gives the rate of growth.

For a local parameter $t=x-a$ or $t=1/x$, a tame branch has an
expansion in $k((t^{1/e}))$ with $p\nmid e$. Its index is the least
such $e$. We include all points of the projective line, in particular
infinity.

\begin{theorem}\label{th:main}
If $f$ is transcendental, there is a constant $0<c_f\le1$ such that
for every sufficiently large $p$ one of the following holds.
\begin{enumerate}
\item The order of $G_p$ is divisible by $p$.
\item The order of $G_p$ is prime to $p$ and some local branch of
$f_p$ has index at least $c_fp$.
\end{enumerate}
In either case $G_p$ has an element of order at least $c_fp$ and
\begin{equation}\label{eq:linear}
                             d_p\ge c_fp .
\end{equation}
\end{theorem}

In the first case the group contains an element of order $p$ and
acts faithfully on the $d_p$ roots. In the second case local rotation
permutes at least $c_fp$ roots in one cycle. The distinction matters
because a bound for the order of an arbitrary permutation alone would
give a much weaker degree estimate. Section~\ref{sec:example} gives a
diagonal with $d_p=p-1$ at every odd prime.

\subsection{Previous results}
Furstenberg \cite{Fur} established algebraicity in positive
characteristic for rational diagonals and Deligne \cite[Introduction]{Del}
treated algebraic inputs. Adamczewski and Bell \cite[Theorem~1.2]{AB}
proved a polynomial upper bound in $p$ for a fixed integral algebraic
input. Adamczewski, Bostan and Caruso \cite{ABC,ABC2} give explicit
bounds using linearized polynomials. In particular, their
Theorem~1.1 and Remark~1.2 in \cite{ABC2} bound the dimension needed
for a linear representation of the reduction group in terms of the
input series. Our question concerns a lower bound for each large prime.

Caruso, F\"urnsinn and Vargas-Montoya \cite[Theorem~1.1]{CFV} obtain
a representation in the differential order for a class of
hypergeometric series over specified residue fields. Their
Conjecture~2.2.6 asks for uniform control of fields of constants and
groups for D-finite series. We work over algebraically closed constants.
We show that the conjugates span a space of dimension at most the
minimal differential order over these constants. We make no assertion
about the field over which the representation can be defined.
For exact group calculations in particular families see also Caruso,
F\"urnsinn, Vargas-Montoya and Zudilin \cite{CFVZ}.

\subsection{Why the scale is linear}
In characteristic $p$ the derivative kills both $1$ and $t^{-p}$. To control a
pole one must see more than the first digit of its order. The
coefficient of $u^{p^i}$ in $(1+u)^m$ modulo $p$ reads digit $i$ of
$m$, even for a rational $m$ of denominator prime to $p$.

There is a cost. Divided derivatives of a differential system need
not be integral in its given basis. For a system of rank $r$ we
construct a lattice on which all orders below $p^h$ act integrally.
One basis uses derivatives only through order
\[
                       b_h=(r-1)(1+p+\cdots+p^{h-1}).
\]
A second basis retains the local exponents. In passing between them
the valuation of a solution vector can decrease by $O(b_h+1)$.
Thus the precision is $p^h$ while the loss is $O(p^{h-1})$.
For an index $e$ we must multiply the loss by $e$ to compare integers.
When $e<cp$ with $c$ small, the resulting congruence becomes an
equality as $h$ increases at the \emph{fixed} prime. This explains
both the linear scale and the need for arbitrarily many digits.

Sections~\ref{sec:lattices}--\ref{sec:height} prove
Theorem~\ref{th:bounded}, using only the input established in
Appendix~\ref{app:input}. For Theorem~\ref{th:main} the number of roots
can grow, so their elementary symmetric functions no longer have
bounded complexity. We replace roots by lines. A line with bounded
orbit gives a logarithmic derivative with bounded degree and height.
Lifting a sum of such lines reduces the problem to a classical
rank-one algebraicity statement. Appendix~\ref{app:line} gives a proof
by doubling divisors.

\section{Two bases for divided derivatives}\label{sec:lattices}

\subsection{The differential hypothesis}
Write $\dd=d/dx$. For a nonzero $f$ whose derivatives span a finite
dimensional space over $\Q(x)$, let $r$ be its dimension. The first
$r$ derivatives, starting with $f$, form a basis, since a dependence
persists under differentiation. Put
\[
     Y_{\rm orig}=(f,\dd f,\ldots,\dd^{r-1}f)^t,\qquad
     \dd Y_{\rm orig}=M Y_{\rm orig}.
\]
A row $q$ represents $qY_{\rm orig}$. Differentiating the represented
function acts on rows by
\[
             Tq=\dd q+qM,\qquad T^{[n]}=T^n/n!,\qquad B_n=T^{[n]}I,
\]
where the last operation acts row by row.
Give rational functions the Gauss norm at $p$, the largest coefficient
norm for polynomials and the quotient norm for fractions, with
$|p|_p=p^{-1}$. Multiplicativity follows by reducing polynomials
after scaling. For matrices use the maximum entry norm.

\begin{proposition}\label{prop:input}
For a nonzero diagonal as in Section~1, the dimension $r$ is finite.
At all sufficiently large primes $f$ is coefficientwise integral,
$f_p$ is algebraic, and
\begin{equation}\label{eq:radius}
                   \limsup_{n\to\infty}\norm{B_n}_p^{1/n}\le1 .
\end{equation}
The system has logarithmic frames with rational residue eigenvalues
at every point, including infinity.
\end{proposition}

A logarithmic frame in the coordinate $t$ means a rational change of
basis over algebraic constants for which the matrix of $tT_t$ on the
basis is regular at $t=0$. Its value there is the residue. At an
ordinary point the original frame has residue zero.
Appendix~\ref{app:input} proves the proposition, including the
passage through residues of algebraic functions. The finite dimension
is also a consequence of Lipshitz's theorem \cite{Lip}. The assertion
about exponents is the regularity principle of Katz
\cite[Theorem~13.0]{Katz}. The estimate \eqref{eq:radius} concerns
the full system. We never infer it from integrality of a single series.

The proof below applies more generally to a D-finite $f\in\Q[[x]]$
integral outside finitely many primes whose derivative space satisfies
\eqref{eq:radius} at all large primes. In this version restrict the
conclusions to primes with algebraic reduction. The zero series is
algebraic and will be omitted.

For a scalar let $\dd^{[n]}a=[u^n]a(x+u)$. This definition works
in either characteristic. For rational functions it has Gauss
operator norm at most one, by the binomial formula and formal division
after scaling the denominator to norm one. The rule
\begin{equation}\label{eq:product}
 T^{[n]}(aq)=\sum_{j=0}^n(\dd^{[j]}a) T^{[n-j]}q
\end{equation}
shows that \eqref{eq:radius} is unchanged by rational basis changes.
It passes to subspaces and quotients stable under differentiation
by an adapted basis, and to tensor products by convolution. These
arguments use $\max_{j\le n}\log^+\norm{B_j}_p=o(n)$, an equivalent
form of \eqref{eq:radius} obtained by discarding a fixed initial segment.
It is also unchanged under integral translations and inversion.
For inversion substitute $x/(1+xu)-x$ for the Taylor increment in $x$.
This series has zero constant term and integral Gauss coefficients.

\subsection{A basis of small order}
Fix a large prime. Work in $t=x-\tilde a$ or $t=1/x$ over a finite
unramified extension of $\Q_p$. Let $\OK$ be the Gauss valuation ring
of the rational function field in $t$. Its uniformizer is $p$, with
residue field $k_0(t)$ for a finite field $k_0$. Choose a logarithmic
frame at the point and use $T=T_t$ in this frame. By a lattice we
mean a free $\OK$-module of full rank in the row space.
Starting with $L_0=\OK^r$, set
\begin{equation}\label{eq:lattice}
 D_i=T^{[p^i]},\qquad
 L_{i+1}=\sum_{m\ge0}\OK D_i^m L_i .
\end{equation}

\begin{lemma}\label{lem:cheap}
For $h\ge1$, $L_h$ is a lattice stable under $T^{[j]}$ for $j<p^h$.
It has a basis matrix $W$ whose rows are integer multiples of
$T^{[b]}e_\ell$ for standard rows $e_\ell$, with
\[
                        b\le b_h=(r-1)\sum_{i=0}^{h-1}p^i.
\]
The entries have a common denominator with numerator and denominator
degrees at most $C(b_h+1)$, where $C$ depends only on the degrees
and rank of the initial system in this frame.
\end{lemma}

\begin{proof}
Suppose $L_i$ is a lattice stable through order $p^i-1$. The identity
\[
             D_i^m=\frac{(mp^i)!}{(p^i!)^m}\,T^{[mp^i]}
\]
has multiplier of valuation $v_p(m!)$ by counting multiples of powers
of $p$. For fixed $p,i$ this grows linearly in $m$, whereas
\eqref{eq:product} and \eqref{eq:radius} allow a loss of only $o(m)$
on the bounded set $L_i$. Thus $L_{i+1}$ lies between $L_0$ and
$p^{-a}L_0$ for some $a$. Elimination over a discrete valuation ring
gives a free module of rank $r$.

Write $S_m$ for the span in \eqref{eq:lattice} through $m$.
The earlier divided derivatives preserve $S_m$ by commutation
and the product rule. The same rule gives $D_i S_m\subset S_{m+1}$
and
\[
                  D_i(av)-aD_i v\in S_m
                  \quad(a\in\OK,\ v\in S_m).
\]
Thus $L_{i+1}$ is stable under $D_i$. Multiplying the operators
corresponding to the digits of $j<p^{i+1}$ gives $T^{[j]}$ times
a unit, since addition without carries gives zero valuation in the
multinomial coefficient.

Now reduce the $S_m$ in $L_{i+1}/pL_{i+1}$. The first image is nonzero,
since $L_i\subset pL_{i+1}$ would put every iterate there.
If consecutive images coincide, applying $D_i$ shows that all
subsequent images coincide, since $D_i$ preserves $pL_{i+1}$.
The dimension is $r$, so the image through $r-1$ is full.
For a basis $v_j$ of $L_i$, the rows $D_i^m v_j$ suffice, since
$D_i^m(av_j)-aD_i^m v_j\in S_{m-1}$ for $m\ge1$ by induction.
Choose rows with independent images. Their determinant in a basis
of $L_{i+1}$ is a unit, so they form a basis. Each step adds at most
$(r-1)p^i$ to the order. The composition factors are integers.

Finally, for a common polynomial denominator $Q$ of the connection
matrix, ordinary differentiation gives denominator $Q^b$ and
numerator degree $O(b+1)$ at order $b$. Passing to $Q^{b_h}$ proves
the last assertion.
\end{proof}

\subsection{A basis that preserves the residue}
A small order controls poles, but a rational change of frame can
introduce a pole at the very point where we want to read an exponent.
The next basis avoids this problem. It requires no degree bound.

\begin{lemma}\label{lem:poly}
The lattice $L_h$ has a polynomial basis matrix $U$ of nonzero
constant determinant whose inverse is polynomial with integral
coefficients.
\end{lemma}
\begin{proof}
Start with $I$. If the current lattice $L$ is properly contained
in $L_h$, then $(L\cap pL_h)/pL$ is nonzero. Indeed multiply an
element outside $L$ in $L_h$ by the least power of $p$ putting it
in $L$. In current coordinates choose a nonzero row of this
$k_0(t)$-space. Clear denominators and divide out the common
polynomial factor. The resulting primitive row completes to a
unimodular polynomial matrix by the Euclidean algorithm. Lift its
elementary operations to integral polynomial operations, lifting
constant scalings to units. Divide the chosen new row by $p$.
It remains in $L_h$, the inverse stays integral polynomial, and the
determinant valuation decreases by one. It is bounded below by
the determinant valuation of $L_h$, with equality precisely when
the two lattices coincide.
\end{proof}

\section{Bounding the poles of a tame branch}\label{sec:poles}

Fix a finite set $\Sigma$ containing zero, infinity and all poles of
the original system. Include all algebraic conjugates of its points.
At these points choose once and for all logarithmic frames as in
Proposition~\ref{prop:input}. At every other point keep the original
frame. Write $D$ for a common positive denominator of all residue
eigenvalues, including zero. Omit finitely many primes so that
the centres remain distinct, the fixed changes of basis and their
inverses are Gauss integral and the logarithmic matrices remain
regular at their centres after reduction. Use the same notation for
$\Sigma$ after reduction. At another finite centre lift its coordinate
to an integral element of an unramified extension. Such a lift is
obtained by lifting a separable irreducible polynomial over the residue
field. The initial degrees in Lemma~\ref{lem:cheap} are uniformly
bounded, since outside $\Sigma$ we only translate.

\begin{proposition}\label{prop:pole}
There are $c>0$ and an integer $B\ge1$, independent of $p$ and the
centre, with the following property. Let $F$ be a nonzero $k$-linear
combination of conjugates of $f_p$. Suppose at some point it has
an expansion in $k((t^{1/e}))$ with $p\nmid e$ and $e<cp$. Then
\begin{enumerate}
\item its order, normalized by $\ord t=1$, is at least $-B$ at a
point of $\Sigma$ and at least zero elsewhere,
\item if the conjugates split in a common tame local field, all
powers in this expansion belong to $D^{-1}\Z$, and outside $\Sigma$
they are integers.
\end{enumerate}
\end{proposition}

\subsection{Reading digits at the centre}
Write $Y=R Y_{\rm orig}$ in the chosen frame and let $C$ be the
constant term of its Euler matrix. For $0\le j<p^h$ put
\[
             C_j(t)= t^j(T_t^{[j]} U) U^{-1}.
\]
These matrices are Gauss integral by stability of the lattice.
Since $t^jT_t^{[j]}=\binom{tT_t}{j}$ by the product rule,
they are regular at the centre and
\begin{equation}\label{eq:euler}
                C_j(0)=U(0)\binom Cj U(0)^{-1}.
\end{equation}
Indeed $t\dd_t$ kills the constant term of a regular coefficient.
The denominators in $t$ come only from the logarithmic matrix,
since both polynomial basis matrices $U$ and $U^{-1}$ have constant
determinant. A denominator for the logarithmic matrix can be chosen
integral with unit constant term. Clearing a power of it shows that
Gauss integrality permits reduction at $t=0$, even when $U$ itself
has denominators in $p$.

Write $\alpha_1,\ldots,\alpha_r$ for the eigenvalues of $C$.
For any common eigenvector of the $\overline C_{p^i}(0)$,
$0\le i<h$, the list of eigenvalues is
\begin{equation}\label{eq:simul}
                   \left(\overline{\binom{\alpha_j}{p^i}}\right)_{i<h}
                   \quad\text{for a single }j .
\end{equation}
To see the simultaneous assertion, introduce independent variables
$X_i$. By \eqref{eq:euler} and triangularization the characteristic
polynomial of $\sum_i X_i C_{p^i}(0)$ is
\[
                \prod_{j=1}^r
                \left(Z-\sum_{i<h} X_i\binom{\alpha_j}{p^i}\right).
\]
All the binomial coefficients are $p$-integral by continuity from
nonnegative integers in $\Z_p$. Reduce the identity and substitute
the linear form coming from the common eigenvector. One factor must
vanish identically. This is why the residue exponent cannot change
from digit to digit.

\subsection{What may be reduced}
A matrix integral for the Gauss norm need not be regular at the
origin of the given Taylor series. To separate these issues work in
the $p$-adic completion of $\OK_{\rm const}[[x]][1/x]$, where
$\OK_{\rm const}$ is the integer ring of the chosen local constants.
Its residue field is $k_0((x))$. A polynomial of Gauss norm one is a
unit there, by lifting its Laurent inverse modulo $p$ and summing a
geometric series. This embeds the Gauss valuation ring, as one checks
by clearing denominators. We can invert $p$ for intermediate identities.

The scalar Taylor operators in $t$ preserve the completed ring. In
$x$ this follows by integral binomial coefficients, including those
of negative powers, and continuity. Translation leaves the operators
unchanged and inversion uses $x\mapsto x/(1+xu)$.
The column $Y$ is integral there. The entries of $WY$ are integral
as well, since they are integer multiples of scalar divided
derivatives of entries of $Y$. The matrix $UW^{-1}$ is Gauss
integral, being a transition between two lattice bases. Consequently
\begin{equation}\label{eq:eval}
 \begin{split}
 V=\overline{UY}&=\overline{UW^{-1}}\,\overline{WY},
       \qquad \overline Y=\overline{U^{-1}}V,\\
 t^j\dd_t^{[j]}V&=\overline C_j(t)V\qquad(0\le j<p^h).
 \end{split}
\end{equation}
In particular $\overline{WY}$ is computed by applying the indicated
scalar divided derivatives to $\overline Y$. The bar over a product
always means reduction of the product.

An algebraic element of $k((x))$ is separable over $k(x)$. Otherwise
its irreducible equation after clearing denominators involves only
$p$th powers of the unknown. Group powers of $x$ by their residues
modulo $p$. Each group must vanish separately and taking $p$th roots
gives a smaller equation. On a separable extension Taylor substitution
extends uniquely by solving the defining equation coefficient by
coefficient, dividing by its nonzero derivative. Thus it commutes
with conjugation, and its coefficients satisfy the product and
iteration rules by uniqueness. In a tame expansion these operators
are the binomial operators on fractional powers, by the same
uniqueness applied to a root of $t$.

It follows that \eqref{eq:eval} holds with $f_p$ replaced by any
$k$-linear combination $F$ of its conjugates. In this assertion
$\overline Y(F)$ is obtained by the reduced frame change from the
ordinary derivatives of $F$, and $V(F)$ by the first formula in
\eqref{eq:eval}. These are linear differential expressions over
$k(x)$ in characteristic $p$.

\subsection{Comparing orders}
\begin{proof}[Proof of Proposition~\ref{prop:pole}]
Let $m_0$ be the least order of the entries of $\overline Y(F)$,
and $m_h$ the least order for $V(F)$. Both are finite because
$F\ne0$, the initial gauge is invertible, and \eqref{eq:eval} recovers
$\overline Y(F)$. We claim that
\begin{equation}\label{eq:cost}
                    m_0-C_*(b_h+1)\le m_h\le m_0
\end{equation}
with a fixed $C_*$. The upper bound follows from the polynomial
inverse in Lemma~\ref{lem:poly}. For the other direction each
derivative used in $\overline{WY}$ lowers order by at most $b_h$.
Write $W=N/Q$ with the degree bounds of Lemma~\ref{lem:cheap}.
The matrix
\[
                     UW^{-1}=\frac{Q U\operatorname{adj}N}{\det N}
\]
has a denominator of degree at most $rC(b_h+1)$. Scale the denominator
to norm one. Its numerator is then integral by Gauss integrality, so
the reduced denominator bounds the pole order. No estimate for the
degree of $U$ enters this argument.

Take the leading vector of $V(F)$ at $t^{m_h}$. By \eqref{eq:eval}
it is a common eigenvector with eigenvalues
$\overline{\binom{m_h}{p^i}}$ for $i<h$. For $m\in\Z_p$ these are
the digits of $m$. For nonnegative integers expand
$(1+u)^m=\prod_i(1+u^{p^i})^{m_i}$ modulo $p$ in terms of the
digits $m_i$, and then use continuity. Equation~\eqref{eq:simul} gives
\[
                          m_h-\alpha_j\in p^h\Z_p
\]
for some $j$, which may depend on $h$.

Choose $0<c<1$ so small that for all large primes and every $h\ge1$,
\[
           De C_*(b_h+1)<p^h/2\qquad\text{when }e<cp .
\]
This is possible since $(b_h+1)/p^h\le(r-1)/(p-1)+1/p$.
Now fix the prime and branch. For large $h$,
$De(|m_0|+\max_j|\alpha_j|)<p^h/2$, with ordinary absolute values.
By \eqref{eq:cost} the integer $De(m_h-\alpha_j)$ has absolute
value less than $p^h$ and is divisible by $p^h$. Hence $m_h=\alpha_j$.
It follows that $m_0\ge\min_j\alpha_j$. Undoing the fixed gauge gives
the asserted pole bounds, since at ordinary points the gauge is the
identity and every exponent is zero.

For the second assertion separate the classes of powers modulo $\Z$
by averaging the rotations of the tame parameter against the inverse
characters of the cyclic group. Each nonzero part is still a linear
combination of conjugates, has denominator dividing $e$ and has
only one class of powers. Rational gauges and the derivatives in
\eqref{eq:eval} preserve that class. The equality $m_h=\alpha_j$
for this part identifies the class with one of the residue classes
of the exponents. Outside $\Sigma$ only the integral class occurs.
\end{proof}

\section{Bounded degree and bounded height}\label{sec:height}

We recall the elementary local splitting argument needed here and
later. Suppose $p\nmid |G_p|$. Embed $E_p$ into an algebraic closure
of $k((t))$. After any extension of the local base the group of the
compositum over that base injects into $G_p$ by restriction. Every
irreducible factor of the root polynomial thus has degree prime to $p$.

Consider a monic irreducible factor of degree $n>1$ over the current
Laurent field. Translate to kill the coefficient of degree $n-1$.
With the current uniformizer denoted by $s$ and the lower coefficients
by $a_i$, set
\[
                 b=\min_{a_i\ne0}\frac{\ord_s a_i}{n-i}.
\]
Substitute $s^b Z$ and divide by $s^{nb}$, adjoining a root of $s$
if necessary. The new polynomial is integral, and its reduction has
a nonzero lower coefficient and no term of degree $n-1$. It cannot
be a power of a single linear factor, since $p\nmid n$. Lift a
coprime factorization and continue by induction on degree. The
lifting used here is elementary. For coprime monic factors $A,B$
the equation $uB+vA=w$ with $\deg u<\deg A$, $\deg v<\deg B$ has
a unique solution for any $\deg w<\deg(AB)$ by coprimality and
dimension. This corrects the factors one power of the uniformizer
at a time, and completeness gives the lift.

All roots now lie in a common fractional power field. The $p$-part
of its index gives a purely inseparable extension of the prime-to-$p$
part, so separability puts every root in the latter. Its rotations
restrict to elements of $G_p$ because they permute the roots. The
orbit length of a branch is its least index, by taking the greatest
common divisor of the exponents of its parameter with the common
index.

\begin{proof}[Proof of Theorem~\ref{th:bounded}]
An equation in characteristic zero bounds the degrees upon clearing
denominators and reducing away from finitely many primes. Conversely
suppose $d_p\le d$ on an infinite set. For $p>d$ the order of $G_p$
divides $d!$, so all indices are at most $d$. For $p>d/c$ the pole
bound of Proposition~\ref{prop:pole} applies to every conjugate.

The elementary symmetric functions of these conjugates have pole
orders at most $dB$ at $\Sigma$ and no other poles. Multiply the
monic equation by $\prod_{a\in\Sigma\setminus\{\infty\}}(x-a)^{dB}$.
The bound at infinity shows that every coefficient is a polynomial
of degree at most
\[
                           H=dB|\Sigma|.
\]
Thus the finite list
\begin{equation}\label{eq:columns}
                    x^i f^j,\quad 0\le i\le H,\quad 0\le j\le d
\end{equation}
is dependent after reduction at infinitely many primes. Every
full-size minor of its coefficient matrix is rational and vanishes
modulo infinitely many primes. Hence all vanish. Since the row space
has a finite basis, the columns are dependent over $\Q$, as required.
\end{proof}

\begin{corollary}\label{cor:certificate}
Suppose $f$ is transcendental. Choose a nonsingular square submatrix
of full column size in \eqref{eq:columns}. Clear denominators row by
row and let $M$ be the resulting nonzero integer determinant. Outside
the excluded primes and for $p>\max(d,d/c)$, every prime with
$d_p\le d$ divides $M$.
\end{corollary}
\begin{proof}
The polynomial relation just constructed makes the reduced columns
dependent. Clearing the denominators preserves this dependence at
every prime of coefficientwise integrality.
\end{proof}

One can take the gcd of several such determinants. The certificate
presupposes the pole constants and the excluded primes. It gives
no estimate for the first row indices witnessing independence.

\section{The dimension of the conjugate span}\label{sec:span}

The remaining problem is that many roots can have small poles.
The matrix of \eqref{eq:columns} grows with their number. A different
dimension stays bounded even if the number of roots tends to infinity.

\begin{proposition}\label{prop:span}
Let $V_p\subset E_p$ be the $k$-linear span of the conjugates of
$f_p$. At every sufficiently large prime with algebraic reduction,
$\dim_k V_p\le r$. The action of $G_p$ on $V_p$ is faithful.
\end{proposition}

\begin{proof}
Take the original frame in $x$ and choose $h$ with $p^h>N$.
The rows $T^{[j]}e_1$ for $0\le j\le N$ lie in $L_h$. Express them
in the basis $W$ and evaluate on $Y_{\rm orig}$. The coordinate
matrix is Gauss integral and the column $WY_{\rm orig}$ is integral
by Lemma~\ref{lem:cheap}. Reduction gives a factorization of the
column of divided derivatives through a matrix over $k(x)$ with
$r$ columns. The same matrix works for every conjugate by uniqueness
of Taylor substitution. Thus
\[
           \left(\dd_x^{[j]}F_i\right)_{0\le j\le N,\,1\le i\le s}
\]
has rank at most $r$ over $E_p$ whenever $F_i\in V_p$.

Here is the higher Wronskian argument in this setting
(cf.~\cite{GV}). Choose a finite point $a\in k$ at which a monic
separable defining polynomial of a primitive element of $E_p$
has regular coefficients and nonzero discriminant. Exclude also
the poles of the rational coefficients expressing the finitely
many $F_i$ in its power basis. A simple root lifts recursively,
embedding $E_p$ in $k((x-a))$ with all $F_i$ regular. At $a$ the
matrix becomes the first $N+1$ coefficient rows of the series
$F_i$. If the $F_i$ are independent over $k$, these rows have rank
$s$ for large $N$, by finite dimensionality. Hence $s\le r$.
An element acting trivially fixes the roots generating $E_p$.
\end{proof}

Ordinary derivatives alone would fail in this argument even for
the two functions $1,x^p$. The use of all orders also makes the
bound independent of the number of variables in the original
diagonal representation.

\section{From small inertia to logarithmic derivatives}\label{sec:lines}

Assume henceforth that there are infinitely many sufficiently large
primes for which
\begin{equation}\label{eq:small}
       p\nmid |G_p|,\qquad
       \text{every local branch of $f_p$ has index less than $cp$},
\end{equation}
with $c$ as in Proposition~\ref{prop:pole}. At each such prime
apply that proposition to the roots individually. It follows that
every element of $V_p$ has orders at least $-B$ at $\Sigma$, with
powers in $D^{-1}\Z$, and ordinary power series elsewhere.
Here we use the common denominator $D$ \emph{after} treating the
branches individually. A least common multiple of the original
indices need not be less than $cp$.

\subsection{A finite group lemma}
We include the prime-to-$p$ form of Jordan's theorem. For the
classical theorem and its history see \cite[Theorem~1.1]{Br}.

\begin{lemma}\label{lem:jordan}
A finite subgroup of $\mathrm{GL}_s(k)$ of order prime to $p$ with
$s\le r$ has an abelian normal subgroup of index at most $J(r)$.
\end{lemma}
\begin{proof}
The entries lie in a finite field. Lift the matrices to the integers
of an unramified local field with this residue field. If they multiply
correctly modulo $p^j$, write
\[
                   A_g A_h A_{gh}^{-1}=I+p^j c(g,h)\pmod {p^{j+1}} .
\]
Associativity gives, over the residue field,
\[
        c(g,h)+c(gh,l)=g\cdot c(h,l)+c(g,hl),
\]
with the conjugation action. Average over $l$, writing $b(g)$
for the average of $c(g,l)$. Then
$c(g,h)=b(g)+g\cdot b(h)-b(gh)$, so replacing $A_g$ by
$(I-p^j b(g))A_g$ with any lifts corrects the error. The limit is
faithful by reduction. Its finitely many entries generate a field
embeddable in $\C$ by sending a transcendence basis to algebraically
independent complex numbers and extending algebraically. Averaging
a Hermitian form makes the representation unitary.

Choose $0<\epsilon<1/4$ smaller than the distance from $1$ of every
nontrivial root of unity of order at most $r$. In operator norm let
$S$ be the elements within $\epsilon$ of the identity. The subgroup
$A$ generated by $S$ is normal. Different coset representatives are
$\epsilon$-separated in the compact unitary group, giving the desired
index bound. For unitary $a,b$, expansion of $ab-ba$ gives
\[
                 \norm{[a,b]-I}\le2\norm{a-I}\norm{b-I}.
\]
Long enough left-nested commutators in $S$ are therefore trivial
by finiteness. Descend in length. If those of length $l+1$ are
trivial, one of length $l\ge2$ centralizes $A$. On each irreducible
summand for $A$ it is scalar by invariance of eigenspaces, and it
has determinant one there since it is a commutator. Thus the scalar
has order at most $r$ and lies within $\epsilon$ of $1$. It is one.
The summands exist by taking orthogonal complements. This proves
that $A$ is abelian.
\end{proof}

\subsection{Counting zeros using an orbit of lines}
By Proposition~\ref{prop:span} and Lemma~\ref{lem:jordan} we can
diagonalize $A$ on $V_p$. Its elements commute and their orders
are prime to $p$. Decompose $f_p$ as a sum of at most $r$ nonzero
eigenvectors, discarding finitely many primes at which $f_p=0$.
For each such $u$ the line $ku$ has an orbit of size
$b\le J(r)$ since $A$ fixes it. Thus $u'/u$ has at most $b$
conjugates. To bound the height of an equation for $u'/u$ we must
also control the zeros of $u$.

\begin{lemma}\label{lem:orbit}
There are constants independent of the prime which bound the
absolute order of $u$ at zero and both degrees of a nonzero polynomial
over $k$ satisfied by $u'/u$ over $k(x)$.
\end{lemma}
\begin{proof}
Choose group translates $v_1,\ldots,v_b$ of $u$ representing the
lines of the orbit, with $v_1=u$. Their product transforms by a
character. Hence $(\prod_i v_i)^{|G_p|}$ is rational.
At a point $a$ choose any local embedding and put
\[
                       s_a=\sum_{i=1}^b\ord_a(v_i),
\]
with base uniformizer of order one. This sum is independent of the
embedding, and $\sum_a s_a=0$ by taking the divisor of the rational
power. Each negative term is at least $-B$ and occurs only at
$\Sigma$. In any choice of one embedding per point, the sum of
all positive orders is therefore at most $bB|\Sigma|$. This
bounds the individual orders at zero.

Outside $\Sigma$ all orders are nonnegative integers. If any
representative vanishes in any embedding, then $s_a\ge1$. Thus there
are at most $bB|\Sigma|$ such points, uniformly over the embeddings.
At every remaining ordinary point all the $v_i$ are power series
units. At an arbitrary finite point their logarithmic derivatives
have at worst simple poles in base order, by differentiating a
fractional power times a unit. At infinity $d/dx=-t^2d/dt$, so
these derivatives are regular there.

The coefficients of $\prod_i(Z-v_i'/v_i)$ are invariant under $G_p$,
since rescaling a representative by a constant changes no logarithmic
derivative. They are rational with poles of order at most $b$ on
a bounded number of points and none at infinity. Clearing these
poles proves the assertion.
\end{proof}

At zero put $x=t^D$ and use a single local embedding. We have proved
that at all primes in \eqref{eq:small}
\begin{equation}\label{eq:sum}
      f_p(t^D)=\sum_{i=1}^l u_i(t),\qquad
      h_i=t\,\frac{du_i/dt}{u_i},\qquad 1\le l\le r ,
\end{equation}
where $u_i\in k((t))^*$ have bounded integer orders and each $h_i$
satisfies an equation of bounded bidegree. Indeed $h_i$ is obtained
from the preceding logarithmic derivative by multiplying by $Dx$
and substituting $x=t^D$. The degrees of the $u_i$ themselves
may still be large.

\section{Lifting a sum of lines}\label{sec:lift}

A finite matrix sufficed in Section~\ref{sec:height} because the
unknown relation was linear in its coefficients. In \eqref{eq:sum}
the equations are nonlinear, and the summands have infinitely many
coefficients. We first preserve all polynomial identities and then
show that only finitely many constants are needed.

\begin{proposition}\label{prop:lift}
Under \eqref{eq:small} there is a decomposition in
$\overline{\Q}((t))$, with $x=t^D$,
\[
                     f=\sum_i y_i,\qquad
              \frac{\dd_x y_i}{y_i}\text{ algebraic over }\Q(x).
\]
The $y_i$ can be chosen linearly independent over the field of
elements of $\overline{\Q}((t))$ algebraic over $\Q(x)$.
\end{proposition}
\begin{proof}
Pass to an infinite subsequence with fixed $l$ and fixed orders
in \eqref{eq:sum}. For each $i$ normalize a fixed nonzero coefficient
of its polynomial equation to one, passing to a further subsequence.
List all integer polynomials in the countably many coefficient
positions of the series and defining polynomials. For each test in
turn keep an infinite subsequence on which it either always vanishes
or never vanishes. Choose increasing primes along the diagonal of
these nested subsequences. Each test now has an eventual truth value.

The eventually vanishing polynomials form a prime ideal. Indeed
if neither factor eventually vanishes then both are eventually
nonzero. No nonzero integer lies in the ideal. In the fraction
field of the quotient the identities \eqref{eq:sum} therefore hold
in characteristic zero, with $f_p$ replaced by $f$. Use the equations
$t u_i'=h_i u_i$ to avoid division. Each coefficient identity involves
finitely many positions since lower orders are fixed. The leading
coefficients survive, as do the normalized equations. Each $h_i$
is algebraic over the new constant field with $t$ adjoined.

To descend the constants, let $P(t,h)=0$ be a separable equation
for one of these power series. Write $\lambda t^a$ for the first
term of $P_Z(t,h)$. For $n>a$, expanding at the truncation through
degree $n-1$ shows that
\begin{equation}\label{eq:implicit}
       0=[t^{n+a}]P(t,h_{<n})+\lambda h_n .
\end{equation}
Terms quadratic in the omitted tail start at $2n>n+a$. Thus all
coefficients lie in the ring generated by finitely many initial
ones, the polynomial coefficients and $\lambda^{-1}$. For
$u=t^m v$ with $v(0)\ne0$, the equation $tv'=(h-m)v$ has $h(0)=m$
and requires only division by positive integers thereafter.

Consequently all these data belong to a finitely generated
$\Q$-algebra inside a field. Include inverses of the initial
nonzero coefficients of the $v$ and of a nonzero coefficient of
each chosen polynomial. This algebra has a map to $\overline{\Q}$.
Indeed take a transcendence basis of its fraction field and write
the generators in a power basis of the finite separable extension
of the resulting rational function field. Specialize the basis
parameters to rational numbers avoiding the finitely many denominators
in these expressions and in the monic defining polynomial. Sending
the primitive element to a root of the specialized polynomial
preserves every relation by monic division. We obtain the required
sum over algebraic constants, since $\dd_x=(Dt^{D-1})^{-1}\dd_t$.

The indicated field of algebraic elements is closed under
differentiation by implicit differentiation. Select a basis of the
span of the summands from among them over this field. In the expression
for $f$ absorb each nonzero algebraic multiplier into the corresponding
basis element and discard terms with zero coefficient. The logarithmic
derivatives remain algebraic.
\end{proof}

\subsection{The arithmetic carried by each line}\label{sec:base}
We explain carefully which primes are used now. The decomposition
was obtained on an infinite subsequence. The arithmetic of each line
will come from the initial differential equation at \emph{all}
sufficiently large primes.

Let $L$ be a finite extension of $\Q(x)$ containing the logarithmic
derivatives in Proposition~\ref{prop:lift}. A Gauss factor means a
field factor after tensoring with the completion for the Gauss norm.
Choose a primitive element of $L$ with monic equation and exclude
primes at which its coefficients fail to be integral or its
discriminant is not a unit. The reduced polynomial is separable.
The coprime lifting argument of Section~\ref{sec:height} splits the
completed algebra accordingly. In each factor the power basis for
the lifted irreducible factor has maximum coefficient norm, by
reduction to a field. In the product the same holds for the original
power basis, by the Chinese remainder theorem modulo $p$. In
particular all the factors have uniformizer $p$.

Scalar Taylor substitution preserves the integral ring in this
product. Substitute into the monic equation and determine the
coefficients of the translated primitive element recursively,
dividing by its unit polynomial derivative. This extends the
scalar rule to the integral power basis. Each idempotent remains
fixed by uniqueness of its lift, so the assertion holds in each
factor. These observations also apply to finite extensions of a
rational function field in several variables, one derivation at a time.

\begin{lemma}\label{lem:inherit}
Each line generated by $y_i$ over $L$ satisfies
\eqref{eq:radius} at all Gauss factors for all sufficiently large primes.
\end{lemma}
\begin{proof}
Extend the original system to $L$. The scalar bound just proved
and \eqref{eq:product} preserve \eqref{eq:radius}.
The actual span of the derivatives of $f$ over $L$ is a differential
quotient of this extension, since further relations may appear.
It lies in the direct sum of the $Ly_i$. Projection to each
summand commutes with differentiation and hits $y_i$ on $f$.
Thus the line is a quotient. Use adapted bases, which are fixed
in characteristic zero and have integral transition matrices and
inverses at all but finitely many primes.
\end{proof}

Conversely, if a line over $L$ satisfies \eqref{eq:radius} at all
the factors, its restriction of scalars satisfies that estimate over
$\Q(x)$. Apply \eqref{eq:product} to the power basis and use the
product norm description above.

\section{The rank-one step}\label{sec:rankone}

An algebraic logarithmic derivative by itself gives no reason for a
function to be algebraic. For example $\exp x$ has logarithmic
derivative one. Its divided derivatives relative to itself are
$1/n!$, which fail \eqref{eq:radius} at every prime.

\begin{proposition}\label{prop:line}
Let $g$ belong to a finite extension $L$ of $\Q(x)$. Suppose the
line defined by $Y'=gY$ satisfies \eqref{eq:radius} at every Gauss
factor for all sufficiently large primes. Then some positive integer
multiple of $g\,dx$ is $du/u$ for an algebraic function $u$.
In particular, if $Y\in\overline{\Q}((t))^*$ with $x=t^D$ and
$g$ belongs to this field, then $Y$ is algebraic over $\Q(x)$.
\end{proposition}

This is a case of the rank-one algebraicity results of
D.~V. and G.~V. Chudnovsky \cite{CC}, also covered by the solvable
group theorem of Bost \cite[Theorem~2.9]{Bo}. Indeed on a smooth
open curve with function field $L$ over its constant field remove
the poles and branch points. The form defines a flat connection on
the trivial multiplicative group bundle. At a good prime the
$p$th iterate of the connection in the $x$ direction is linear on
reduction and nilpotent by the factorial estimate in
Appendix~\ref{app:input}, hence zero on this line. This gives
vanishing curvature in the sense of that theorem, since $\dd_x$
spans the tangent space on this open set. Trivialization on a
finite cover gives an algebraic horizontal section.
Appendix~\ref{app:line} proves the proposition directly. The idea
is to double a tuple of points on the curve. A coefficient
determinant then sees repeated dilation by two, while its
denominators at finite places stay under control.

\begin{proof}[Proof of Theorem~\ref{th:main}]
If \eqref{eq:small} holds infinitely often, apply
Proposition~\ref{prop:lift}, Lemma~\ref{lem:inherit} and
Proposition~\ref{prop:line} in turn. Each summand is algebraic,
hence so is $f$. Thus for a transcendental $f$ only finitely many
primes satisfy \eqref{eq:small}. Take $c_f=c$.

When $p\mid |G_p|$, count the $p$-tuples of group elements with
product one. Their number $|G_p|^{p-1}$ is divisible by $p$.
Cyclic permutation preserves this set, so the number of fixed
tuples is divisible by $p$ as well. Besides the identity tuple
there is a nonidentity constant tuple, giving an element of order
$p$. Its faithful action has a $p$-cycle. Otherwise the rotation
argument of Section~\ref{sec:height} gives a cycle of length at
least $c_fp$. This proves both conclusions.
\end{proof}

\section{A diagonal of degree exactly \texorpdfstring{$p-1$}{p-1}}\label{sec:example}

Consider the classical elliptic series
\[
 f=\sum_{j\ge0}\binom{2j}{j}^{\!2}x^j
  =\diag\frac{1}{(1-z_1-z_2)(1-z_3-z_4)} .
\]
The Lucas congruence gives the familiar upper bound $p-1$
(cf.~\cite[\S1]{AB}). We give the matching local calculation so
that sharpness of the ramification estimate is visible as well.

For odd $p$ put $m=(p-1)/2$ and $A_p=\sum_{j=0}^m\binom{2j}{j}^2x^j$
over $k$. For $0\le j<p$, take the coefficient of $u^{pn+j}$ in
\[
             (1+u)^{2(pn+j)}=(1+u^p)^{2n}(1+u)^{2j}
                        \quad\bmod p .
\]
If $j>m$ the units digit of $2j$ is less than $j$, giving zero.
Otherwise the coefficient is $\binom{2n}{n}\binom{2j}{j}$ modulo
$p$. Squaring gives $f_p=A_p f_p^p$.

Now $A_p(0)=1$ and
$A_p(1/16)=\sum_j\binom mj^2=\binom{2m}{m}\ne0$ by
$\binom{2j}{j}=(-4)^j\binom{-1/2}{j}$.
The coefficient recurrence, including the last term since $2m+1=p$,
gives for $\theta=x\dd_x$
\[
                         \theta^2 A_p=4x(2\theta+1)^2 A_p .
\]
At a multiple root $a$ of order $l\ge2$ the lowest term of the
differential equation has coefficient equal to the initial
coefficient at $a$ times $a^2(1-16a)l(l-1)$. This is nonzero
since $l\le m<p$. Thus every root is simple. At any such root
$f_p^{p-1}=1/A_p$ forces order $-1/(p-1)$, so the index and degree
are both $p-1$. Indeed the degree is at most $p-1$ and local
splitting applies by Section~\ref{sec:height}. The unbounded
degrees also prove transcendence in characteristic zero.

\begin{corollary}\label{cor:powers}
For each integer $a\ge1$ the ordinary power $f^a$ of this elliptic
series is a transcendental rational diagonal. Its degree and largest
local index modulo every odd prime equal
\[
                        \frac{p-1}{\gcd(a,p-1)} .
\]
In particular the constant in \eqref{eq:linear} cannot be chosen
uniformly over transcendental rational diagonals.
\end{corollary}
\begin{proof}
If $R(X)$ and $S(Y)$ use disjoint variable lists, then the diagonal of
\[
             \frac{R(X)S(Y)}
             {(1-w\prod_iX_i)(1-w\prod_jY_j)}
\]
is the ordinary product of their diagonals. At common index $N$
the two powers of $w$ add to $N$ and leave complementary indices
in the two lists. Iterate this construction. With $g=\gcd(a,p-1)$,
the $(p-1)/g$ power of the reduction of $f^a$ is $A_p^{-a/g}$.
The order at a simple root gives the matching lower bound.
The degrees tend to infinity. For $a=2^j$ there are arbitrarily
large primes with $a\mid p-1$, since each prime divisor of
$2^{2^l}+1$ has $2$ of order $2^{l+1}$ modulo that prime. Let $l$
and then $j$ grow.
\end{proof}

\begingroup
\raggedright

\endgroup
\appendix

\section{The differential input for diagonals}\label{app:input}

We prove Proposition~\ref{prop:input}. The issue in taking a residue
is that a high derivative may introduce a high pole. Reducing one
pole at a time by division can obscure the size of the denominators.
Instead we invert an Euler operator on a whole interval of orders
by a single integer-valued polynomial.

\subsection{Regularity in one direction}\label{sec:gauss}
We spell out some elementary arithmetic used when a parameter or a finite algebraic extension occurs. Write $K=\mathbb Q(z_1,\ldots,z_b)$, allowing $b=0$. At good primes its Gauss valuation ring has uniformizer $p$ and residue field $\mathbb F_p(z_1,\ldots,z_b)$. For any fixed finite extension use a primitive element, clear fixed denominators, and exclude primes killing the discriminant or leading coefficients. A primitive element exists by taking generic linear combinations of generators that distinguish the finitely many embeddings. The monic defining polynomial then gives a separable algebra on reduction. One may use any of its field factors, with the corresponding unramified coefficient valuation. Explicitly, over the completed base, a coprime monic factorization on reduction lifts by correcting the two factors modulo each successive power of $p$. The correction equation $uB+vA=w$ with the two degree bounds is bijective by coprimality and dimension. Each irreducible reduced factor gives an extension in which the norm in the power basis is the maximum of coefficient norms, by reduction. This justifies the norm calculations there. Any fixed finite list of nonzero algebraic elements and their inverses is integral at all these extensions away from finitely many primes, by including their field norms among the exclusions. The same description works for extensions of $K(x)$.
In a parameter field we always take the Gauss norm in all independent
variables. To study the $x$ direction the parameters are held constant.

\begin{lemma}\label{lem:regular} Under \eqref{eq:radius} for every sufficiently large prime, a system over $K(x)$ has logarithmic frames at every point in the $x$ coordinate, including infinity. The eigenvalues of the matrix of $tT_t$ at $t=0$ in such a frame are rational numbers. Here a logarithmic frame has a regular matrix for $tT_t$ on the basis at the point. The frame may be over a finite extension of $K$.

\end{lemma}
\begin{proof} For almost every $p$ the matrix $M$ is Gauss integral. Modulo $p$ the $p$th operator power $T^p$ is linear over the function field, by the product rule and $\partial^p=0$ there. It is nilpotent since
\[
T^n I=n!B_n,\qquad v_p(n!)=n/(p-1)+O_p(\log(n+1)).
\]

The factorial estimate follows by counting multiples of $p^j$. In particular in rank $r$ the $r$th power of the reduced $T^p$ is zero. For $D=tT_t$ the operator $D^p-D$ is nilpotent too. The identity $D^p-D=t^pT_t^p$ on reduction follows by commuting coefficients to the left, then determining the terms below order $p$ by applying the scalar identity to $1,t,\ldots,t^{p-1}$.

Choose a cyclic row $e$ in characteristic zero. To construct one, at a regular point prescribe its derivatives through order $r-1$ successively so that the values there of $e,Te,\ldots,T^{r-1}e$ form the standard basis. These prescriptions are triangular with unit diagonal and a polynomial realizes them. Then $e,De,\ldots,D^{r-1}e$ are a rational basis over the function field in the local coordinate $t$. Write $D^r e=\sum_{j<r}a_jD^j e$. Suppose some $a_j$ has a pole. Define
\[
\lambda=\max_{j<r}\frac{-\operatorname{ord}_t a_j}{r-j}>0.
\]

In the basis $t^{j\lambda}D^j e$ after a fixed root substitution in $t$, the action of $D$ is $t^{-\lambda}$ times a regular matrix, plus Euler differentiation on scalar multipliers. Its leading constant matrix is a companion matrix with superdiagonal ones and at least one nonzero last-row entry, hence is not nilpotent. In $D^n$ applied to that basis the coefficient at $t^{-n\lambda}$ is the $n$th power of that matrix, since Euler differentiation never decreases order. This computation survives reduction at every sufficiently large prime. It contradicts $(D^p-D)^r=0$ by the leading term of $D^{pr}$. The scalar identity still holds on the root extension because the root denominator is prime to $p$ and the Euler weights lie in the prime field. This proves regularity of all the $a_j$.

In any logarithmic basis defined over a fixed finite extension of the parameter field, Euler differentiation kills the constant coefficient of regular functions. Thus if $C$ is the constant matrix, $(C^p-C)^r=0$ on reduction. Every eigenvalue of $C$ reduces into the prime field in every factor for almost all $p$. Such an algebraic function $\alpha$ is a rational number. We give the elementary arithmetic argument.

All conjugates reduce into $\mathbb F_p$, so the coefficients of the minimal polynomial of $\alpha$ over $K$ reduce to constants for almost all $p$. A rational function with this property is constant, by comparing the coefficient minors of its numerator and denominator. Hence $\alpha$ is algebraic over $\mathbb Q$ and its minimal polynomial splits completely modulo almost all primes. After an integer scaling take it integral, of degree $m$.

In $R=\mathbb Z[\alpha]$ there are $O_R(X)$ ideals of finite index at most $X$. For an ideal of index $n$, two elements in an integer coefficient box of side just greater than $n^{1/m}$ in the power basis coincide modulo the ideal. Their nonzero difference $\beta$ has norm $O_R(n)$ by the multiplication determinant. Therefore the ideal contains $\beta R$ with bounded index over it. For each $\beta$ there are boundedly many choices, since an overgroup of index $b$ lies in $b^{-1}\beta R$ and the quotient by $\beta R$ has size $b^m$. There are $O_R(X)$ possible differences.

On the other hand complete splitting at all large primes gives $m$ distinct ideals of index $p$ for each, by evaluation. Intersect independent choices at distinct primes to get at least $m^{\omega(n)}$ distinct ideals of squarefree index $n$ composed of these primes, by the Chinese remainder theorem. For real $s>1$ the series of inverse index powers is $O_R(1/(s-1))$ near one by summation by parts. Its lower bound $\prod_{p\ {\rm large}}(1+mp^{-s})$ is comparable to $(\sum n^{-s})^m$, since the local ratios differ from one by $O_m(p^{-2s})$. Integral comparison gives $m=1$. This proves the lemma. \end{proof}

\subsection{Eliminating one variable}

Let $K=\mathbb Q(x_1,\ldots,x_b)$ and let a rank $r$ space over $K(z)$ have commuting differential operators $T_z,T_1,\ldots,T_b$ satisfying \eqref{eq:radius} separately at all large primes. In a fixed basis take a squarefree polynomial $P\in K[z]$ containing all finite poles of their matrices and the point $z=0$. Put
\[
V=K[z,1/P]^r,\qquad \mathcal H=V/T_z V.
\]

Here the quotient is of $K$-vector spaces, since $T_z$ kills $K$ on scalars. It inherits the other operators by commutation and the product rule.

\begin{lemma}\label{lem:residue} $\mathcal H$ is finite dimensional over $K$ and satisfies \eqref{eq:radius} in the remaining variables.

\end{lemma}
\begin{proof} We will replace a row $v\in V$ of pole orders at most $m$ at the roots of $P$ and at infinity by a representative with fixed pole bounds. The cost in Gauss norm at each fixed good prime will be at most $\exp(o(m))$ times its original norm as $m\to\infty$. Constants may depend on the system and the prime.

Split $P$ over a fixed finite normal extension of $K$. At each finite root $\beta$ take $t=z-\beta$, and at infinity take $t=1/z$. Use the logarithmic frames of Lemma~\ref{lem:regular} for the $z$ direction. The operator
\[
A=T_z\circ (z-\beta)=1+tT_t
\quad\text{or at infinity}\quad A=T_z\circ z=1-tT_t
\]
preserves order filtrations in that frame, with the indicated scalar multiplications performed first. On the layer $t^{-j}$ its eigenvalues are $1+\alpha-j$ or $1-\alpha+j$ respectively for residue eigenvalues $\alpha$. Choose $L$ so large that these are nonzero for $j>L$, and let $D'$ be a common positive denominator. In the frame $v$ has pole order at most $m+C$ for fixed $C$. On the quotient of orders from $-(m+C)$ through $-L-1$, $D'A$ has only nonzero integer eigenvalues of absolute value at most $M=O(m+1)$. Each has multiplicity at most $r$ since each fixed eigenvalue of the residue contributes at most once to any particular integer over all layers. Enlarge $M$ to at least one.

The polynomial
\[
Q_M(X)=\prod_{1\le |k|\le M}(1-X/k)
=(-1)^M\binom{X-1}{M}\binom{X+M}{M}
\]
has $Q_M(0)=1$. Thus $Q_M(D'A)^r$ kills this quotient by triangularization or the characteristic polynomial. The polynomial
\[
J(X)=D'\frac{1-Q_M(X)^r}{X}
\]
gives $v-AJ(D'A)v$ of pole order at most $L$ in the local frame. The calculation of $J(D'A)v$ can be made in the \emph{original} rational frame, using the logarithmic frame only to verify what it achieves.

To bound the cost, a polynomial of degree $N$ taking integer values at every integer is an integral linear combination of $\binom Xj$, $0\le j\le N$, by its successive forward differences at zero. Apply this to $1-Q_M^r$, whose constant term vanishes. Since $\binom Xj/X=\binom{X-1}{j-1}/j$ for $j>0$, the polynomial $J$ multiplied by $\operatorname{lcm}(1,\ldots,2rM)$ is integer-valued. This property is preserved under any integral affine substitution, in particular $X=D'(1\pm Z)$. Its divided-binomial expansion in $Z$ therefore has cost at most $p^{\lfloor\log_p(2rM)\rfloor}$ at the prime $p$. Substitute $Z=tT_t$. The operators $\binom{tT_t}{j}=t^jT_t^{[j]}$ have norms at most $\exp(o(m))$ uniformly for $0\le j\le2rM$ by \eqref{eq:radius}, \eqref{eq:product} and the coordinate calculation in Section~\ref{sec:lattices}. For this assertion, a sublinear upper bound on the logarithm through order $j$ gives a sublinear upper bound on the maximum through $O(m)$ by splitting off finitely many initial terms. Consequently the claimed norm cost holds for $J(D'A)v$.

At a finite point take the principal part of $(z-\beta)J(D'A)v$ in the original frame. At infinity take the strictly positive polynomial powers of $z$ in $zJ(D'A)v$. Subtract $T_z$ of each such part from $v$, using the original $v$ for every point. Truncation changes the local correction by a regular row, whose derivative under $T_z$ has at most fixed poles there. Every correction for a different point is regular there before applying $T_z$. The rational gauge back from the logarithmic frame costs a fixed order. Thus the new row has bounded poles independent of $m$.

There is no extra Gauss loss from these truncations. All poles of the rational rows being truncated lie among the specified points. At good primes the finite centres are integral with pairwise unit differences. A common denominator of powers of the monic linear factors has norm one. After removing the local power the remaining factors invert with integral Taylor coefficients, also at infinity after factoring out the degree. This bounds coefficient extraction by the original Gauss norm. Taking the principal part back to the rational field has the same bound. Applying $T_z$ has bounded norm. We may use common $D',M,L,C$ at conjugate centres, so the sum of corrections descends to $K$ by permutation of the centres. This proves the representative estimate.

The space of rows with the resulting fixed pole bounds is finite dimensional over $K$ by a common denominator and a numerator degree bound. Its linear projection to $\mathcal H$ is bounded in any fixed bases at every good prime, by the same common denominator description. Choose representatives there for a basis of $\mathcal H$. The rows $T_i^{[n]}$ applied to these representatives have pole orders $O(n+1)$ by the product rule and norm at most $\exp(o(n))$ by \eqref{eq:radius} and \eqref{eq:product}. Use the estimate just proved with an upper bound $m$ growing linearly in $n$. The resulting coordinates in $\mathcal H$ satisfy \eqref{eq:radius}. \end{proof}

\subsection{Iterated residues}\label{app:iter}
Write $m$ for the number of variables of $F$. An algebraic series $F$ over $\mathbb Q$ is integral coefficientwise outside finitely many primes. For a direct proof put $z_i\mapsto v z_i$ with a new variable $v$. Take a separable polynomial equation for this series over $\mathbb Q(z_1,\ldots,z_m)(v)$, cleared to polynomial coefficients. The leading derivative coefficient in $v$ and the finitely many initial homogeneous parts control all subsequent coefficients by the following triangular recursion. Indeed, for a series $H$ with equation $P(v,H)=0$ and
$P_Y(v,H)$ of initial term $\lambda v^a$, the coefficient of
$v^{n+a}$ for $n>a$ is $\lambda H_n$ plus an expression in
earlier coefficients, since two omitted terms cost at least $2n$.
The initial data are integral for Gauss norms at good primes, with the derivative coefficient a unit in the Gauss field. This proves integrality of the actual polynomial coefficients of all the homogeneous parts. Exclude also primes destroying the original algebraic relation.

Write $z=(z_1,\ldots,z_{m-1})$. The desired series is the successive constant term in the $z_i$ of
\[
F(z_1,\ldots,z_{m-1},x/\prod z_i).
\]

Use iterated Laurent series, with $x$ outermost. At each fixed power of $x$ this is a power series in the other variables multiplied by a Laurent monomial. The substitution is an invertible rational change of independent variables, so the resulting element is algebraic over $\mathbb Q(x,z)$. The finite extension generated by it, with the ordinary partial derivatives, is a finite differential space satisfying \eqref{eq:radius} at good primes. Indeed the integral power-basis calculation of Section~\ref{sec:gauss} applies
to the field generated by the series. At all good primes its
primitive element has monic integral equation with unit discriminant.
In its Taylor expansion, recursive implicit differentiation in
the sense of formal substitution divides only by the unit derivative
of that equation. Thus all Taylor coefficients of the power basis
are Gauss integral in each variable, and the derivatives commute by unique extension from the rational field. Take as the element to integrate this function divided by $\prod z_i$.

For the first elimination take the coefficient of $z_i^{-1}$ in the innermost variable, coefficientwise in the outer variables. This operation kills $T_{z_i}$ on the realized functions, is linear over the remaining rational field, and commutes with the other derivatives by Laurent differentiation. These properties also follow directly by iterating the Laurent multiplication rule, whose sums at a fixed outer coefficient are finite. Choose $P$ in Lemma~\ref{lem:residue} large enough also to contain poles of the chosen row. The residue map factors through $\mathcal H$, and its image, a differential quotient over the remaining field, satisfies \eqref{eq:radius}. The image realizes the next integrand in the remaining Laurent series field. Repeat. After all steps $f$ belongs to a finite differential space satisfying \eqref{eq:radius}, so its actual derivative span does as well. With one variable the algebraic field itself suffices.

\subsection{Reduction in positive characteristic}
We give the digit argument for algebraicity to complete the proof.
It is the finite-dimensional form of the section-operator method
used in \cite{AB,ABC,ABC2}.

Work over $\mathbb F_p$, writing $F$ again for the reduced series. For a digit vector $a$ with entries from $0$ through $p-1$, let $\Lambda_a$ retain coefficients of indices $p n+a$ and reindex by $n$. Then $\Lambda_a(H J^p)=\Lambda_a(H)J$. Algebraicity gives a polynomial linear relation among $F,F^p,\ldots,F^{p^m}$ by finite field-extension dimension. If the first nonzero term has index $i>0$, apply a digit operator keeping a nonzero coefficient of that multiplier. This decreases the first index by one. Thus unless $F=0$ one has
\[
F=\sum_{i=1}^m (A_i/B) F^{p^i},\qquad B\ne0.
\]

Let $H_0$ bound every separate variable degree of the multipliers $A_i,B$. The span over $\mathbb F_p$ of $P F^{p^j}/B$, $0\le j<m$, with every separate degree of $P$ at most $H_0$, contains $F$ and is stable under all digit operators. For $j>0$ move $B^{p-1}$ into the numerator to use denominator $B^p$. For $j=0$ substitute the displayed relation first and use the numerators $P A_i B^{p-2}$. Each has separate degrees at most $pH_0$ before digit extraction. If $B$ is not a unit in the series ring, use these identities in the iterated Laurent field, where the digit operators extend by the same exponent decomposition, including negative exponents.

Taking the diagonal on all series reached from $F$ gives a finite dimensional space stable under the univariate digit operators, since a diagonal digit uses the identical digit in every variable. Let $L$ be the field generated over $\mathbb F_p(x)$ by a basis of this last space. The digit reconstruction $h=\sum_{a=0}^{p-1}x^a(\Lambda_a h)^p$ implies $L=L^p(x)$. Thus $[L:L^p]\le p$. If a finitely generated field over $\mathbb F_p$ has transcendence degree $b$, that degree over its $p$th powers is $p^b$. Indeed this is the monomial basis calculation for a transcendence basis, and passing to a finite extension does not change it since Frobenius preserves the degree of that finite extension on taking powers. Hence $b=1$ and $f_p$ is algebraic over $\mathbb F_p(x)$. This completes the proof of Proposition~\ref{prop:input}.

\section{Rank one by doubling a divisor}\label{app:line}

We prove Proposition~\ref{prop:line}. The determinant argument is
a form of the arithmetic algebraicity method of \cite{CC,Bo}.
To see why a curve enters, think of integrating $g\,dx$ along paths.
Integer residues remove the local ambiguity of the exponential around
poles. There can still be periods along closed paths on the curve.
We will move several points together so that one rational function
relates the product of their local solutions to its square. Repeated
squaring then amplifies the orders in a coefficient determinant.

\subsection{The curve and ordinary germs}\label{app:ordinary}
We may replace the initial field by $\mathbb Q(x,g)$, since the quantities $Y^{(n)}/(n!Y)$ lie there and each good Gauss factor has an extension to the larger field by factoring the defining polynomial over a completion. Embed the algebraic constants in $\mathbb C$ and use the geometric function field $K=\overline{\mathbb Q}(x,g)$, choosing the component in question. Conjugate choices satisfy the same estimates. Here and below a calculation in finitely many algebraic constants can be made over a number field. We recall the construction of the curve.

Take the roots of an irreducible equation for a primitive function over $\overline{\mathbb Q}(x)$ outside the zeros of its leading coefficient, discriminant and infinity. Analytic continuation gives a finite covering. Around each omitted point fill one disc for each cycle of the local permutation, with coordinate $z$ such that $x-a=z^e$, or $1/x=z^e$ at infinity. On the punctured disc the root is single valued and has polynomial growth by the monic polynomial bound $|y|\le1+\max|a_j|$ for monic coefficients $a_j$. It extends meromorphically by Laurent expansion. This gives a compact surface $C$ with the indicated local parameters. The expansions have algebraic coefficients, since successively subtracting a known initial Laurent polynomial and equating the lowest possible terms gives a nonzero polynomial for each next leading coefficient.

The covering is connected. Otherwise symmetric functions of a component give a proper factor with single-valued meromorphic coefficients on the sphere, hence rational functions by subtracting principal parts and using compactness. Their Laurent coefficients at an algebraic centre are algebraic, so they are rational over $\overline{\mathbb Q}$ (solve the finite linear denominator equations, or use finite rank of the infinite coefficient equations). This contradicts irreducibility. The same symmetric-function argument applied to any
meromorphic function on $C$ proves algebraicity over $\mathbb C(x)$. In these arguments a rational function of bounded degrees with an algebraic Laurent series can always be recovered over the algebraic constants by linear algebra.

In particular one may use orders at each point. A nonzero meromorphic function has as many zeros as poles with multiplicities, since the sum of residues of its logarithmic differential is zero. The residue identity follows by integrating on the complement of small discs and cancelling internal edges, or directly by Stokes' theorem there. A holomorphic function on this compact connected surface is constant by the maximum principle.

\begin{lemma}
The form $\omega=g\,dx$ has at most simple poles and all its residues
are rational.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:regular} to the restriction of scalars of the line, justified in Section~\ref{sec:base}. In a logarithmic frame at a base point a solution column on each sheet has the form $v(z)Y$, with $v$ a nonzero meromorphic column (the power basis times a rational gauge). Pullback multiplies the Euler residue by the local index $e$. If $v$ has minimum order $m$, the identity
\[
z v' + v\, z\,\omega/dz = e\,U(z^e)v
\]
with $U$ regular forces $z\,\omega/dz$ to be regular, by comparing lowest orders. Its value plus $m$ is an eigenvalue of $eU(0)$. Thus $\omega$ has only simple poles with rational residues.
\end{proof}

Taking a fixed positive power of $Y$, which preserves \eqref{eq:radius} by tensor products, we may and do assume integral residues.

Let $a_n=Y^{(n)}/(n!Y)\in K$, computed by the equation.
\begin{lemma}
At every good Gauss factor all $a_n$ are integral. At each fixed
ordinary algebraic point outside a finite set, the Taylor coefficients
of the solution with value one are integral outside finitely many
places and grow at most exponentially at each remaining place.
\end{lemma}
\begin{proof}
If $n$ were the first failure, \eqref{eq:product} in rank one would give
\[
\|T^{[n]}u\|=\|a_n\|\|u\|\quad\text{for every scalar }u,
\]
by strict dominance of its term of scalar derivative order zero. Scaling reduces to the integral unit case. Iteration and the integer multinomial factor relating $(T^{[n]})^m$ to $T^{[mn]}$ contradict \eqref{eq:radius}. This works also after the power just taken.

At any fixed ordinary algebraic point outside a fixed exceptional set, the normalized solution germ for $\omega$ with value one therefore has coefficients integral at all but finitely many places of a number field. Here is why evaluation is legitimate uniformly in $n$. Choose a primitive element with monic equation over a ring $\mathcal N[x,1/Q]$, where $\mathcal N$ is a number field, and include in $Q$ the discriminant factors and denominators for $g$. This power-basis ring is closed under $\partial_x$ by implicit differentiation. Every $a_n$ belongs to it. After clearing a power of $Q$ the coefficients in the power basis are polynomials, Gauss integral at good primes by the product norm comparison of Section~\ref{sec:base}. One may make this comparison after enlarging constants, since at every factor the absolute value restricts to a factor of the original field. Evaluation away from the zeros of $Q$ preserves integrality except for finitely many additional primes.

At the exceptional finite places the Taylor coefficients grow at most exponentially in the order. Indeed the coefficients of $g$ at the point satisfy an implicit equation with nonzero derivative in an ordinary parameter. After rescaling that parameter and the difference from the constant term, the recursive equation has integral coefficients and linear coefficient a unit. Explicitly first scale the difference by a sufficiently small constant to make the higher pure terms integral after dividing by the linear coefficient, then scale the parameter to control terms containing it. The equation $Y'=gY$ now bounds the coefficient of degree $n$ by $C_v^n |1/n!|_v$, by induction, which is exponential. At complex embeddings the same exponential estimate follows from ordinary local convergence, for instance by integrating the analytic series and exponentiating. \end{proof}

\subsection{Principal parts and the doubling map}\label{app:double}

We need a local operation on a fixed number of points of $C$ that doubles tangent vectors and is rational on unordered points. We construct it from scratch. In the following construction work first over $\overline{\mathbb Q}$ and extend constants for analytic parameters. Let $B$ be the functions of $K$ regular over all finite $x$ and $B_\infty$ those regular over infinity. Set
\[
H=K/(B+B_\infty),\qquad q=\dim H .
\]

\begin{lemma}
The space $H$ is finite dimensional. Classes of single simple poles
over ordinary fibres span it even after any finite set of fibres is
deleted.
\end{lemma}
\begin{proof}
Indeed $B$ is free of finite rank $[K:\overline{\mathbb Q}(x)]$ over $\overline{\mathbb Q}[x]$. Scale a primitive element to make it integral over this polynomial ring. Its powers up to degree one below the field degree span a free module contained in $B$, by the root bound at finite points. Conversely traces of products of an element of $B$ with these powers are polynomials since they have no finite poles, so $B$ lies in the module spanned by the trace-dual basis. The trace pairing is invertible by the Vandermonde determinant on the distinct conjugates. A submodule of a finite free module over a polynomial ring in one variable is free and finitely generated, by projecting on one coordinate, choosing a generator of the image ideal and inducting on the kernel. With a basis $b_j$ of $B$, write a function as $\sum r_j(x)b_j$. Polynomial parts give zero in $H$ and, at infinity, terms of order $x^{-M}$ or smaller give zero for some fixed large $M$. This proves finiteness.

At an ordinary finite fibre use $x-a$ as coordinate. A prescribed principal part at just one point, zero at all other finite points, is represented by an element of $K$ up to regular terms there. For simple or double poles, take a numerator polynomial in the integral primitive element divided by $(x-a)$ or $(x-a)^2$. Interpolate its values on the distinct sheets and, for a double pole, add $(x-a)$ times another interpolant to fix the first derivatives. Exclude the finitely many bad fibres of this primitive element. The coefficients are rational in the chosen point and $a$, since the other sheets are treated symmetrically (equivalently interpolate using the defining polynomial divided by its selected linear factor). The class of the result in $H$ depends only on the specified finite principal parts. It is rational in the moving points by taking the finite expansion at infinity above.

These simple-pole classes span $H$ even on deleting any finite set of fibres. Indeed the classes of $b_j/(x-a)$ span by the Vandermonde matrix of the first $M$ coefficients at infinity as $a$ varies. Each is the sum of its single-point classes.
\end{proof}

Choose $q$ ordinary points $P_i^0$ with distinct projections $a_i$, avoiding also all poles of $\omega$ and the exceptional fibres of Section~\ref{app:ordinary}, so their simple-pole classes are a basis, choosing successively outside previously used fibres.

If $q=0$, a single simple pole is realizable with no other poles, by subtracting an element of $B$ to regularize at infinity. This function is a degree-one coordinate, since each finite value has one preimage with multiplicity by the zero count. In that coordinate a form with simple poles and integer residues is the logarithmic differential of a product of integer powers of linear factors. Indeed subtract that differential and the remaining holomorphic differential on the sphere is zero, by the coordinate at infinity. The assertion about algebraic constants follows also from the germ argument at the end of Section~\ref{app:det}. We can now take $q>0$.

Write $D_0=\sum_i P_i^0$, and vary $D'=\sum_i P_i$ near it with local coordinates $s_i=x(P_i)-a_i$. In this section a sum of points records multiplicities.
\begin{lemma}
For generic $D'$ near $D_0$ there is a function $R_{D'}$ with divisor
\[
               D_0+W(D')-2D'.
\]
After normalization at a fixed extra point it depends rationally on
the unordered input. The residual divisor $W$ defines a rational map
on unordered tuples whose germ at $D_0$ fixes $D_0$ and has derivative
$2I$.
\end{lemma}
\begin{proof}
The simple-pole classes remain a basis near $D_0$. With arbitrary prescribed double coefficients $A_i$ at $P_i$, there are unique simple coefficients $B_i$ making the total class zero. They are linear in $A$ with coefficients rational in the tuple and regular near $D_0$. Consequently there is a unique meromorphic function $R$ with precisely these prescribed principal parts, no other poles, and value $1$ at a fixed extra ordinary point disjoint from the chosen discs. Indeed a representative with these finite parts can be made regular at infinity by subtracting an element of $B$, and the remaining freedom is a constant.

For precision, this correction is rational in the data and holomorphic in the parameters on a small neighborhood. The interpolated representatives have bounded pole order at infinity, independent of nearby $D'$. Elements of $B$ with this same bound lie in a fixed finite dimensional space, because their polynomial coordinates in the basis $b_j$ are traces against the dual basis and have bounded growth at infinity. Matching polar coefficients is therefore a fixed linear system with a linear right inverse on its image. These arguments also work over complex constants. One can check this last point directly by expanding the finitely many representatives at infinity and solving the same linear equations, whose ranks on the fixed spaces are unchanged by extension of scalars.

Require zeros at all $P_i^0$. Locally write $z=x-a_i$. The expression near $P_i^0$ is
\[
R=1+\frac{A_i}{(z-s_i)^2}+\frac{B_i}{z-s_i}+L_i(z,s,A),
\]
where the regular part $L_i$ is holomorphic in a fixed smaller disc and linear in $A$. The assertions about this regular part follow by subtracting the two Taylor terms of the interpolated numerator at $s_i$. Multiplying the zero conditions by $s_i^2$ gives
\[
A_i-s_i B_i+s_i^2(1+L_i(0,s,A))=0 .
\]

The linear system in $A$ is the identity at $s=0$. Thus $A_i=-s_i^2+O(\|s\|^3)$ and $B_i=O(\|s\|^2)$. The resulting function $R_{D'}$ is rational and symmetric in the moving points by generic uniqueness. For generic nearby $s$ it has $q$ double poles, and its remaining zeros are a tuple $W(D')$ with coordinates
\begin{equation}
w_i(s)=2s_i+O(\|s\|^2).                            \label{eq:b12}
\end{equation}

Indeed $(z-s_i)^2R_{D'}$ vanishes at $z=0$. Divide by $z$ to obtain a holomorphic function with linear term $z-2s_i$, so its remaining simple root is as claimed by the implicit function theorem. These account for all zeros by the total count. The construction yields a holomorphic germ even at collisions with the fixed zeros.

Rational symmetric functions of the resulting tuple are rational symmetric functions of the input. Over the field of rational functions of the generic input the remaining zeros are an unordered set defined by $R_{D'}$ after deleting the fixed zeros. Every automorphism over that field permutes them, so their symmetric rational expressions belong to the field by separability. The zeros are algebraic there by taking the field norm of $R_{D'}$ to the $x$-line. Permuting the input leaves $R_{D'}$ unchanged. Finally the invertible linear part makes the image contain an open
set. Thus no iterate is forced into the exceptional locus of the next
rational map. This proves the assertion for every iterate as well.
\end{proof}

Let $Y_i$ be the normalized solution germ for $\omega$ at $P_i^0$, and put $\Phi(s)=\prod_iY_i(s_i)$. For each parameter differentiate $R_{D'}$ logarithmically in that parameter, multiply by $\omega$ and sum residues on $C$. A moving simple zero contributes minus the form at the zero applied to its velocity. A moving double pole contributes twice the form at the pole applied to its velocity. Fixed zeros give nothing. The poles of $\omega$ contribute their residues multiplied by the parameter logarithmic derivative of $R_{D'}$ there. Thus, writing $d_s$ for parameter differentiation,
\[
d_s\log\Phi(w(s))=2d_s\log\Phi(s)+d_s\log R_*(s),\qquad
R_*(s)=\prod_{P\ {\rm pole\ of}\ \omega}R_{D'}(P)^{\operatorname{res}_P\omega}.
\]

This computation holds for generic parameters and extends as an identity of germs. At zero all three functions have value one. Integer residues make $R_*$ symmetric rational in the points. Hence for each $n\ge1$,
\begin{equation}
\Phi(w^{\circ n}(s))=R_n(s)\Phi(s)^{2^n},             \label{eq:b13}
\end{equation}
with $R_n$ symmetric rational in those same points by iteration. Equations \eqref{eq:b12} and \eqref{eq:b13} are the useful features of doubling.

\subsection{A coefficient determinant}\label{app:det}

Take $S_1,\ldots,S_q$ to be the elementary symmetric functions of $x(P_i)$ minus their values at $D_0$. They are local coordinates, since the $a_i$ are distinct and the Jacobian is a Vandermonde determinant. If the normalized germs were transcendental, the functions
\begin{equation}
S^I\Phi^j,\qquad 0\le I_1,\ldots,I_q,j\le d                    \label{eq:b14}
\end{equation}
would be linearly independent over $\mathbb C$. Indeed a relation would give a nontrivial polynomial equation for $\Phi$ over $\mathbb C(s)$, since the $S_i$ are independent polynomials in $s$. Specialize all but one coordinate generically in the discs to get an algebraic equation for the remaining $Y_i$. Such an equation propagates along paths on the connected surface off a finite set, up to constant multiples for the local solutions. Algebraicity over complex constants of a series with algebraic coefficients implies algebraicity over algebraic constants. In fixed polynomial degrees the coefficient equations are linear with algebraic entries, and their row space has a finite basis. We may thus assume independence to obtain a contradiction.

We record a quantitative form of the argument. The constants in the
bound may depend on the original germs and the chosen coordinates.
\begin{lemma}\label{lem:cost}
Put $N=(d+1)^{q+1}$, with $d\ge1$. If the columns \eqref{eq:b14}
are independent, then for every $n\ge1$,
\[
             n\log 2\le C_0+C_n^* d^{-1/q},
\]
where $C_0$ is independent of $n,d$ and $C_n^*$ is independent of $d$.
In particular, fixing any $n$ with $n\log 2>C_0$ bounds the degree
needed for a dependence by
$1+\lfloor(C_n^*/(n\log 2-C_0))^q\rfloor$ in each variable.
\end{lemma}
\begin{proof}
Take the first $N$ independent coefficient rows of \eqref{eq:b14} in graded lexicographic order of the $s$-monomials, skipping dependent rows. Write $\Delta\ne0$ for their determinant, $\nu_i$ for their indices, and $M=\sum_i|\nu_i|$. Counting monomials of degree below a small multiple of $N^{1/q}$ gives
\[
M\gg_q N^{1+1/q},\qquad dN+N\log N=o(M).
\]

All entries belong to a fixed number field. At all but finitely many finite places the entries are integral by Section~\ref{app:ordinary}. At the others their sizes in row $\nu_i$ are at most $\exp(C_v(|\nu_i|+d))$ by coefficient convolution and the ultrametric inequality. At each complex embedding a fixed convergent polydisc gives the same type of bound by Cauchy's estimate. The determinant costs at most an additional $N!$ at an archimedean place. At one chosen complex embedding this gives the lower bound
\begin{equation}
\log|\Delta|\ge -C(M+dN+N\log N) .           \label{eq:b15}
\end{equation}

Indeed the product of all conjugates is the rational field norm. Its absolute value is bounded below by the reciprocal of its possible denominator using the finite-place estimates (factor the rational norm over each $p$-adic algebraic closure). Bound the other complex conjugates above. All constants here are independent of $d$.

Fix a smaller complex polydisc of radius $\rho>0$ where the original point coordinates on their sheets and $\Phi$ are holomorphic on a neighborhood of the closure. For each fixed $n$, all $S_i(w^{\circ n})$ and $R_n$ are quotients of functions holomorphic on this same polydisc, by their rational expressions in the original points. Choose a common denominator $B_n$ not identically zero. It may vanish at zero. Compose the columns \eqref{eq:b14} with $w^{\circ n}$ and multiply them by $B_n^{(q+1)d}$. By \eqref{eq:b13} these germs extend holomorphically to the fixed disc, bounded by $\exp(C_n d)$ there. The constant may depend arbitrarily on $n$. In particular no convergent iterate of a fixed positive radius is being assumed.

Write $\beta$ for the leading graded lexicographic index of $B_n$ and $b\ne0$ for its coefficient. Take the determinant for the new columns at rows $\nu_i+(q+1)d\beta$. It equals
\begin{equation}
b^{(q+1)dN}\,2^{nM}\Delta .                     \label{eq:b16}
\end{equation}

In fact composition by a germ with linear part $2^n I$ multiplies the row of degree $m$ by $2^{nm}$ up to rows of lower degree. Multiplication by a series of first index $\gamma$ shifts rows by $\gamma$ up to earlier rows, since the monomial order respects addition. Each earlier row lies in the span of the previously selected rows. This gives \eqref{eq:b16} by triangularity. Equivalently, the $N$ selected coefficient rows give a nonzero vector in the top exterior power of the dual of the span of \eqref{eq:b14}. When an earlier row is repeated it contributes zero there. The dilation on this one-dimensional space sees the sum $M$ of all the orders, while the common-denominator cost sees only $dN$. Cauchy's estimate on the fixed disc now implies
\[
n(\log 2)M+\log|\Delta|
\le |\log\rho| M+C'_n dN+O(N\log N).
\]

Combine this with \eqref{eq:b15} and divide by $M$. Since
$\log N\ll_q d$, the error is bounded by a constant depending on
$n$ times $d/N^{1/q}\le d^{-1/q}$. This proves the inequality.
\end{proof}

\begin{proof}[Conclusion of the proof of Proposition~\ref{prop:line}]
Fix $n$ first and then take $d$ above the threshold in
Lemma~\ref{lem:cost}. The resulting dependence contradicts
transcendence of the germs.

We have an algebraic nonzero solution germ. For completeness its logarithmic differential is $\omega$ in a finite algebraic extension of $K$. Taking the product of its conjugates over $K$ gives an element of $K^*$ with logarithmic differential the extension degree times $\omega$, by differentiating the product. This also covers the degree-one coordinate case above. Undoing the preliminary power proves Proposition~\ref{prop:line}. In a Laurent series solution the quotient of the corresponding power by that element has derivative zero and is an algebraic constant when the coefficients are algebraic. \end{proof}

\end{document}